\documentclass[reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two groups, two wanted goods: two thirds can always be satisfied}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\eps}{\varepsilon}
\newcommand{\third}{\tfrac13}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\cond}[1]{\textup{(#1)}}

\title[Two groups, two wanted goods]{Two groups, two wanted goods: two thirds can always be satisfied}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Two groups of people divide a set of goods. Every good goes to one group, and all its members can use it. Each person
names two goods and is satisfied if the group gets at least one of them. Segal-Halevi and Suksompong proved that at least
$3/5$ of the members of each group can always be satisfied, showed with three goods that no number above $2/3$ is
possible, and conjectured that $2/3$ can always be attained. We prove this conjecture. In the language of graphs it says:
if $G_1$ and $G_2$ are multigraphs on the same vertex set $V$, then $V$ is the disjoint union of two sets $P$ and $Q$ such
that $Q$ contains at most a third of the edges of $G_1$ and $P$ contains at most a third of the edges of $G_2$. For
$G_1=G_2$ this follows from a largest cut. The proof is elementary. It begins with a division for which the sum of the two
shares of unsatisfied people is smallest. If this division is not good enough, then there are two or three goods that
matter most, and a lemma on splitting a weighted graph into parts of bounded weight shows how to distribute the others.
The proof gives an algorithm with polynomial running time.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{An example}

The flats North and South have found five things in the attic: an atlas, a bike, a chess set, a drum and an easel. Every
thing goes to one of the two flats, and then all tenants of this flat can use it. There are five tenants in each flat,
and each of them names two of the things.
\begin{center}
\begin{tabular}{@{}ll@{}}
North: & atlas and drum, atlas and easel, bike and chess set, bike and easel, chess set and drum.\\[2pt]
South: & atlas and bike, atlas and chess set, bike and drum, chess set and easel, drum and easel.
\end{tabular}
\end{center}
Give the atlas and the bike to North and the other three things to South. In North only the tenant who named the chess
set and the drum gets nothing, and in South only the one who named the atlas and the bike. So in both flats four of the
five tenants get at least one thing that they named.

How well can one always do? Suppose that there are only three things, an atlas, a bike and a chess set, and three
tenants in each flat. In each flat one tenant names the atlas and the bike, one the atlas and the chess set, and one the
bike and the chess set. One of the flats gets at most one of the three things. The tenant of this flat who named the
other two gets nothing. So in this flat at most two thirds of the tenants get something that they named. We show that
two thirds are always possible, in both flats at the same time.

\subsection{The question and what was known}

A \emph{division} $(P,Q)$ of a finite set $V$ of goods between two groups of agents gives the goods in $P$ to the first
group and the goods in $Q$ to the second group, where $P$ and $Q$ are disjoint and $P\cup Q=V$. All agents of a group
profit from every good that the group gets. Segal-Halevi and Suksompong \cite{SHS} asked how many agents of each group can
be treated fairly. They call a division \emph{$h$-democratic fair}, with respect to some notion of fairness, if in each
group it is fair for at least the fraction $h$ of the agents. One of their notions is \emph{1-of-best-$c$ fairness}: a
division is fair in this sense for an agent if, for this agent, what the group gets is worth at least as much as the $c$-th
best good.

\begin{conjecture}[{\cite[Conjecture 3.16]{SHS}}]\label{conj}
For two groups, $2/3$-democratic 1-of-best-2 fairness is always attainable.
\end{conjecture}

They note that this is equivalent to a statement without values: if every agent wants exactly two goods, then there is a
division with which at least two thirds of the agents of each group get at least one of the two goods that they want. For
one direction, let these two goods have the value $1$ and all others the value $0$. For the other direction, let every agent
want two goods with the largest values. In \cite{SHS} a set of goods is never worth less than a part of it, so the division
is fair for an agent whose group gets one of the two.

The question is also on the public list of open questions of Segal-Halevi \cite{List}, since 2018: what is the largest
fraction of the agents in each of two groups that can be guaranteed at least one of their two favorite items?

The example with three goods is \cite[Proposition 3.1]{SHS}, so the fraction cannot be larger than $2/3$. From below,
Segal-Halevi and Suksompong proved $1/2$ with a protocol in which the groups pick goods in turn, by a weighted vote of their
members \cite[Theorem 3.14]{SHS}. An additional rule for goods that many agents want improves this to $3/5$
\cite[Theorem 3.17]{SHS}.

If the two groups have the same wishes, then $2/3$ is possible \cite[Theorem 3.19]{SHS}. In the language of graphs this was
known since 1993: Bollob\'as and Scott \cite[Section 1]{BS1} proved that the vertices of every graph with $m$ edges can be
divided into $k$ classes with at most $2m/(k(k+1))$ edges inside each class, and for $k=2$ this is $m/3$. They use a largest cut.
In \cite{SHS} the argument comes from an answer of Edwards \cite{Edwards}. Regard the agents of one group as the edges of a
multigraph on $V$, and choose a division $(P,Q)$
with the largest number of edges between $P$ and $Q$. No good $v\in P$ has more edges to $P$ than to $Q$, since otherwise we
would move $v$ to $Q$. So there are at most half as many edges inside $P$ as between $P$ and $Q$, and hence at most a third of
all edges lie inside $P$. The same is true for $Q$.

If the groups have different wishes, one division has to serve two graphs. Such questions have been studied for cuts
\cite{KO,Patel}, \cite[Problem 8]{BS2}: there one divides the common vertex set of several graphs such that about half of the
edges of each graph lie
between the two parts. In our problem only one of the two parts matters for each graph, and we want the bound $1/3$ for the edges
inside this part.

\subsection{The result}

\begin{theorem}\label{thm:main}
Let $V$ be a finite set, and let $r$ and $b$ be functions that assign a number $\ge0$ to every subset of $V$ with two
elements. Suppose that the values of $r$ add up to $1$, and that the values of $b$ add up to $1$. Then $V$ is the disjoint
union of two sets $P$ and $Q$ such that the values of $r$ on the pairs inside $Q$ add up to at most $1/3$ and the values of
$b$ on the pairs inside $P$ add up to at most $1/3$.
\end{theorem}

Let $r(\{x,y\})$ be the fraction of the agents of the first group who want the goods $x$ and $y$, and let $b$ be defined
in the same way for the second group. An agent of the first group gets nothing if and only if both wanted goods lie in $Q$,
and an agent of the second group gets nothing if and only if both lie in $P$. So Theorem~\ref{thm:main} implies the
existence of the division in the following corollary. Section~\ref{sec:algorithm} shows how to find it.

\begin{corollary}\label{cor:agents}
Conjecture~\ref{conj} is true. More precisely, let there be $n_1$ agents in the first group and $n_2$ agents in the second
group, each of whom wants two goods. Then there is a division with which at most $n_1/3$ agents of the first group and at
most $n_2/3$ agents of the second group get none of the two goods that they want. The number of steps needed to find one is
bounded by a polynomial in $n_1$, $n_2$ and the number of goods.
\end{corollary}

Together with the example this answers the question in \cite{List}: the largest fraction is $2/3$. In the language of
graphs, for two multigraphs $G_1$ and $G_2$ without loops on the same vertex set $V$ there is a partition $V=P\cup Q$ such
that $Q$ contains at most a third of the edges of $G_1$ and $P$ contains at most a third of the edges of $G_2$. Loops have
to be excluded, because an only good that everybody wants can go to only one of the groups.

\subsection{The idea of the proof}

We call the values of $r$ red weight and those of $b$ blue weight. We begin with a division $(X,Y)$ for which the losses of the two
groups, the red weight inside $Y$ and the blue weight inside $X$, have the smallest possible sum. If it is not as desired, we may assume
that the blue weight inside $X$ is more than $1/3$. We call $v\in X$ a pivot if the blue weight inside $X$ without $v$ is at most $1/3$.
There are two or three pivots, and the pairs of pivots alone have blue weight more than $1/3$ (Section~\ref{sec:xy}). To find a
better division we decide where the pivots go, and distribute the other goods with the help of a criterion
(Proposition~\ref{prop:criterion}). It rests on a lemma that generalizes the argument with the largest cut: a set of goods that does not
have too much blue weight can be split into $N$ parts, each of which can be added to a given set without making its blue weight larger
than $1/3$. An average over the $N$ parts takes care of the red weight. With two pivots one application of the criterion is enough
(Section~\ref{sec:two}). With three pivots we apply it to three choices. If all three failed, two of them would fail for the same reason,
and each of the six possibilities for this contradicts a short inequality (Section~\ref{sec:three}). The proof does not use a computer.

\section{Weights and divisions}\label{sec:weights}

A \emph{weight} on a finite set $V$ assigns a number $w(xy)=w(yx)\ge0$ to every pair $xy$ of different elements of $V$. For a set
$A\subseteq V$ let $w(A)$ be the sum of the weights of the pairs inside $A$, and for disjoint sets $A,B\subseteq V$ let $w(A,B)$ be the
sum of the weights $w(xy)$ with $x\in A$ and $y\in B$. We write $A+v=A\cup\{v\}$ and $A-v=A\setminus\{v\}$, and for $v\in V$ we put
$w(v,A)=w(\{v\},A-v)$. Every pair inside $A$ is counted twice in the sum of the numbers $w(v,A)$ over $v\in A$, so
\begin{equation}\label{eq:basic}
  \sum_{v\in A}w(v,A)=2w(A).
\end{equation}
In three proofs we remove from a set just as many elements as necessary. The next lemma describes what is removed.

\begin{lemma}\label{lem:minimal}
Let $w$ be a weight on a finite set $A$, and let $m(u)\ge0$ be a number for every $u\in A$. For $T\subseteq A$ let
\[
  F(T)=w(T)+E_T\qquad\text{with}\qquad E_T=\sum_{u\in T}\bigl(m(u)+w(u,A\setminus T)\bigr).
\]
Let $q>0$, and let $T$ be a set with $F(T)\ge q$ such that $F(T')<q$ for all proper subsets $T'$ of $T$. If $T$ has at least two
elements, then $w(T)+\frac12E_T<q$.
\end{lemma}

\begin{proof}
The number $F(T)$ is the sum of the weights of all pairs that contain an element of $T$ and of the numbers $m(u)$ with $u\in T$. Let $T$
have $k\ge2$ elements, and let $u\in T$. Every pair inside $T$ contains an element of $T-u$. So $F(T-u)=F(T)-m(u)-w(u,A\setminus T)$, and this is less than
$q$. The sum over all $u\in T$ is $k\,F(T)-E_T<kq$, that is, $w(T)+\frac{k-1}kE_T<q$. Now use $\frac{k-1}k\ge\frac12$.
\end{proof}

From now on $r$ and $b$ are the weights of Theorem~\ref{thm:main}, so $r(V)=b(V)=1$. We call a division $(P,Q)$ \emph{good} if
$b(P)\le\third$ and $r(Q)\le\third$. We have to show that there is a good division. If we exchange $r$ and $b$, then the good divisions
$(P,Q)$ become the good divisions $(Q,P)$. This corresponds to exchanging the two groups.

\section{A criterion}\label{sec:criterion}

\begin{lemma}\label{lem:two}
Let $b$ be a weight on a finite set $M$, and let $m(w)\ge0$ be a number for every $w\in M$. For $Z\subseteq M$ put
$m(Z)=\sum_{w\in Z}m(w)$ and $g(Z)=b(Z)+m(Z)$. Let $L\ge0$ be a number with $m(w)\le L$ for all $w\in M$ and $b(M)+2m(M)\le3L$.
Then $M$ is the disjoint union of two sets $M_1$ and $M_2$ with $g(M_1)\le L$ and $g(M_2)\le L$.
\end{lemma}

\begin{proof}
If $M$ has at most one element, take $M_1=M$ and $M_2=\emptyset$. Now let $M$ have at least two elements. Choose two different
elements $u_1,u_2$ for which $m(u_1)+m(u_2)+b(u_1u_2)$ is as large as possible. Among the partitions $M=A\cup D$ with
$u_1\in A$ and $u_2\in D$ choose one for which $b(A,D)$ is as large as possible. If $g(A)\le L$ and $g(D)\le L$, we are done. If not,
we may assume that $g(A)=L+q$ with $q>0$, because the other case differs only in the names.

Let $A'=A-u_1$. If we move an element $u\in A'$ from $A$ to $D$, then $b(A,D)$ changes by $b(u,A)-b(u,D)$. So the number
$z(u)=b(u,D)-b(u,A)$ is $\ge0$. For $T\subseteq A'$ let $z(T)=\sum_{u\in T}z(u)$. Then
\begin{equation}\label{eq:TD}
  b(T,D)=\sum_{u\in T}\bigl(b(u,A)+z(u)\bigr)=2b(T)+b(T,A\setminus T)+z(T).
\end{equation}

First we bound $g(D)$. By \eqref{eq:TD} for $T=A'$ we have $b(A,D)=b(u_1,D)+2b(A')+b(u_1,A')+z(A')$. Furthermore,
$b(A)+2m(A)=2g(A)-b(A)=2L+2q-b(A')-b(u_1,A')$ and $b(D)+2m(D)=g(D)+m(D)$. The sum of these three numbers is
$b(M)+2m(M)\le3L$. Hence
\begin{equation}\label{eq:gD}
  g(D)\le L-2q-b(A')-z(A')-b(u_1,D)-m(D).
\end{equation}

Next we choose the elements that we move from $A$ to $D$. For $T\subseteq A'$ let
$F(T)=g(A)-g(A\setminus T)=m(T)+b(T)+b(T,A\setminus T)$. Since $F(A')=L+q-m(u_1)\ge q$, there is a set $T\subseteq A'$ with $F(T)\ge q$, and
we choose one that is minimal with respect to inclusion. It is not empty, because $F(\emptyset)=0$. Then $g(A\setminus T)=L+q-F(T)\le L$. We
show that $g(D\cup T)\le L$. Then $M_1=A\setminus T$ and $M_2=D\cup T$ are as desired. By \eqref{eq:TD},
\begin{equation}\label{eq:increase}
  g(D\cup T)-g(D)=m(T)+b(T)+b(T,D)=m(T)+b(T,A\setminus T)+3b(T)+z(T).
\end{equation}

Let $T=\{u\}$. Then the right side of \eqref{eq:increase} is $m(u)+b(uu_1)+b(u,A')+z(u)$. By the choice of $u_1$ and $u_2$ we have
$m(u)+b(uu_1)\le m(u_2)+b(u_1u_2)\le m(D)+b(u_1,D)$. Since $b(u,A')\le b(A')$ and $z(u)\le z(A')$, the bound \eqref{eq:gD}
gives $g(D\cup T)\le L-2q<L$.

Let $T$ have at least two elements. By Lemma~\ref{lem:minimal} the number $m(T)+b(T,A\setminus T)+2b(T)$ is less than $2q$. So the right side of
\eqref{eq:increase} is less than $2q+b(T)+z(T)\le2q+b(A')+z(A')$, and \eqref{eq:gD} gives $g(D\cup T)<L$.
\end{proof}

\begin{lemma}\label{lem:parts}
Let $b$, $m$ and $g$ be as in Lemma~\ref{lem:two}, let $N\ge2$ be an integer, and let $L\ge0$ be a number with $m(w)\le L$ for all
$w\in M$ and $b(M)+2m(M)\le(N+1)L$. Then $M$ is the disjoint union of $N$ sets $M_1,\dots,M_N$, some of which may be empty, with
$g(M_i)\le L$ for all $i$.
\end{lemma}

\begin{proof}
For $N=2$ this is Lemma~\ref{lem:two}. Let $N\ge3$, and suppose that the lemma is true for $N-1$. Let $q=b(M)+2m(M)-NL$, so
$q\le L$. If $q\le0$, we use $N-1$ sets and add the empty set. Let $q>0$. For $T\subseteq M$ let $F(T)=2m(T)+b(T)+b(T,M\setminus T)$. This is the
amount by which $b(M)+2m(M)$ decreases if $T$ is removed from $M$. Since $F(M)=NL+q\ge q$, there is a set $T$ with $F(T)\ge q$, and
we choose one that is minimal with respect to inclusion. It is not empty. Because of $b(M\setminus T)+2m(M\setminus T)\le NL$ the
set $M\setminus T$ is the disjoint union of $N-1$ sets as desired. It remains to show that $g(T)\le L$. This is clear if $T$ has only
one element. If $T$ has more elements, then Lemma~\ref{lem:minimal}, with $2m$ instead of $m$, gives $g(T)=b(T)+m(T)<q\le L$.
\end{proof}

\begin{proposition}\label{prop:criterion}
Let $V$ be the disjoint union of sets $A$, $U$ and $M$, and let $N\ge2$ be an integer. Suppose that
\begin{itemize}
\item[\cond p] $b(U)\le\third$, and $b(U+w)\le\third$ for all $w\in M$,
\item[\cond a] $(N+1)\,b(U)+2\,b(U,M)+b(M)\le\frac{N+1}3$,
\item[\cond b] $N\,r(A)+(N-1)\bigl(r(A,M)+r(M)\bigr)\le\frac N3$.
\end{itemize}
Then there is a good division $(P,Q)$ with $U\subseteq P$ and $A\subseteq Q$.
\end{proposition}

\begin{proof}
Let $L=\frac13-b(U)$, and let $m(w)=b(w,U)$ for $w\in M$. By \cond p we have $L\ge0$ and $m(w)\le L$, and \cond a says that
$b(M)+2m(M)\le(N+1)L$. So Lemma~\ref{lem:parts} gives sets $M_1,\dots,M_N$ with $b(U\cup M_i)=b(U)+g(M_i)\le\frac13$. Let
$Q_i=A\cup(M\setminus M_i)$. A pair inside $A$ lies in all $N$ sets $Q_i$. Every other pair inside $A\cup M$ contains an element
of some $M_j$, so it does not lie in $Q_j$. Therefore
\[
  \sum_{i=1}^Nr(Q_i)\le N\,r(A)+(N-1)\bigl(r(A,M)+r(M)\bigr)\le\tfrac N3 ,
\]
and $r(Q_i)\le\frac13$ for some $i$. Then $(U\cup M_i,Q_i)$ is a good division.
\end{proof}

\section{A division with the smallest total loss}\label{sec:xy}

From now on we suppose that there is no good division, and we derive a contradiction. So for every division $(P,Q)$ we have
$b(P)>\third$ or $r(Q)>\third$. Among all divisions we choose $(X,Y)$ such that $b(X)+r(Y)$ is as small as possible. Then $b(X)>\third$ or
$r(Y)>\third$. If we exchange $r$ with $b$ and $X$ with $Y$, this sum does not change. So we may assume that $b(X)>\third$. We put
\[
  \eps=b(X)-\third>0,\quad R=r(X),\quad\rho=r(Y),\quad C=r(X,Y)=1-R-\rho,\quad c=b(X,Y)=1-b(X)-b(Y).
\]
Moving a single good from one side to the other does not make $b(X)+r(Y)$ smaller, and exchanging $X$ and $Y$ does not either.
This means that
\begin{align}
  r(v,Y)&\ge b(v,X)\quad\text{for }v\in X,\label{eq:moveX}\\
  b(w,X)&\ge r(w,Y)\quad\text{for }w\in Y,\label{eq:moveY}\\
  b(Y)+R&\ge b(X)+\rho.\label{eq:swap}
\end{align}
Let $n$ be the sum of the differences $r(v,Y)-b(v,X)$ over all $v\in X$. Then $n\ge0$ by \eqref{eq:moveX}, and \eqref{eq:basic} gives
$C=2b(X)+n=\frac23+2\eps+n$. Since $C=1-R-\rho$, we have
\begin{equation}\label{eq:sum}
  R+\rho+2\eps+n=\third .
\end{equation}
In particular $r(X)=R<\third$. The division $(Y,X)$ is not good, so $b(Y)>\third$ and $c=1-b(X)-b(Y)<\third$. The sum of
\eqref{eq:moveY} over all $w\in Y$ is $c\ge2\rho$. By \eqref{eq:swap} we have $c\le1-2b(X)+R-\rho$. Together,
\begin{equation}\label{eq:c}
  b(Y)>\third,\qquad 2\rho\le c<\third,\qquad c\le\third-2\eps+R-\rho,\qquad 3\rho\le\third-2\eps+R,
\end{equation}
where the last inequality follows from the two before it.

\begin{lemma}\label{lem:single}
Let $T\subseteq X$ be a set with $b(X\setminus T)\le\third$ such that no proper subset of $T$ has this property. Then $T$ has exactly
one element.
\end{lemma}

\begin{proof}
Since $b(X)>\third$, the set $T$ is not empty. Suppose that it has at least two elements. The property says that the pairs inside $X$ that
contain an element of $T$ have together at least the weight $b(X)-\third=\eps$. So Lemma~\ref{lem:minimal} with $A=X$, $w=b$, $m=0$ and $q=\eps$ gives
$2b(T)+b(T,X\setminus T)<2\eps$. The left side is the sum of $b(v,X)$ over all $v\in T$. Hence
\[
  r(Y\cup T)=\rho+r(T)+\sum_{v\in T}b(v,X)+\sum_{v\in T}\bigl(r(v,Y)-b(v,X)\bigr)<\rho+R+2\eps+n=\third
\]
by \eqref{eq:moveX} and \eqref{eq:sum}. But $b(X\setminus T)\le\third$, so $(X\setminus T,Y\cup T)$ is a good division. Contradiction.
\end{proof}

We call $v\in X$ a \emph{pivot} if $b(X-v)\le\third$. Let $H$ be the set of all pivots.

\begin{lemma}\label{lem:H}
We have $b(H)>\third$. There are two or three pivots, and every pivot $v$ satisfies
\begin{equation}\label{eq:pivot}
  r(v,Y)+\rho>\third .
\end{equation}
\end{lemma}

\begin{proof}
Suppose that $b(H)\le\third$. Then $T_0=X\setminus H$ satisfies $b(X\setminus T_0)\le\third$. Let $T\subseteq T_0$ be minimal with
respect to inclusion among the sets with $b(X\setminus T)\le\third$. By Lemma~\ref{lem:single} we have $T=\{v\}$ for some $v$, and
this $v$ is a pivot. But $T_0$ contains no pivot. Contradiction.

Let $v$ be a pivot. Since $b(X-v)\le\third$ and $(X-v,Y+v)$ is not good, we have $\third<r(Y+v)=\rho+r(v,Y)$.

Since $b(H)>0$, there are at least two pivots. If there were four, then the sum of \eqref{eq:pivot} over them would give
$4\rho+C>\frac43$. Because of $C=1-R-\rho$ this means $3\rho>\third+R$, which contradicts \eqref{eq:c}.
\end{proof}

\section{Two pivots}\label{sec:two}

Suppose that there are exactly two pivots $u$ and $v$. Then $b(uv)=b(H)>\third$. Let $W=V\setminus\{u,v\}$, and choose the names such
that $b(u,W)\le b(v,W)$. We apply Proposition~\ref{prop:criterion} with $A=\{v\}$, $U=\{u\}$, $M=W$ and $N=2$. For $w\in W$ we have
\[
  b(uw)\le b(u,W)\le\tfrac12\bigl(b(u,W)+b(v,W)\bigr)\le\tfrac12\bigl(1-b(uv)\bigr)<\third .
\]
Since $b(U)=0$, this is condition \cond p. Condition \cond a holds because
$2b(u,W)+b(W)\le b(u,W)+b(v,W)+b(W)=1-b(uv)<1$. Since $Y\subseteq W$ and by \eqref{eq:moveX}, we have
$r(u,W)\ge r(u,Y)\ge b(u,X)\ge b(uv)$. Hence $r(v,W)+r(W)\le1-r(u,W)\le1-b(uv)<\frac23$, and this is condition \cond b. So there is a
good division, a contradiction. Hence there are exactly three pivots.

\section{Three pivots}\label{sec:three}

Now let $H=\{1,2,3\}$ and $S=X\setminus H$. For $v\in H$ let $d_v=b(v,X)$ and $p_v=r(v,Y)$, and let
\[
  t=\sum_{s\in S}b(s,X)=2b(S)+b(S,H).
\]
\subsection{Some inequalities}
By \eqref{eq:basic}, \eqref{eq:moveX} and \eqref{eq:pivot} we have, for every $v\in H$,
\begin{gather}
  b(X-v)=\third+\eps-d_v,\qquad d_1+d_2+d_3+t=2b(X)=\tfrac23+2\eps,\label{eq:d}\\
  p_v\ge d_v,\qquad p_v>\third-\rho,\qquad p_1+p_2+p_3=C-r(S,Y)\le1-R-\rho-t .\label{eq:p}
\end{gather}
Moreover, for all $i\ne j$ in $H$,
\begin{gather}
  t<2\eps,\qquad R+t<2\rho,\label{eq:t}\\
  d_i+d_j>c+4\eps,\label{eq:dd}\\
  3(d_i+d_j)>\third+2c+8\eps.\label{eq:ddd}
\end{gather}
For the first part of \eqref{eq:t}, note that $t\le2\bigl(b(S)+b(S,H)\bigr)=2\bigl(b(X)-b(H)\bigr)$ and $b(H)>\third$. For the second part, add the
three inequalities $p_v>\third-\rho$ and use the last part of \eqref{eq:p}. For \eqref{eq:dd}, let $k$ be the third pivot. By \eqref{eq:p}
and \eqref{eq:swap},
\[
  d_k\le p_k<(1-R-\rho-t)-2\bigl(\third-\rho\bigr)=\third+\rho-R-t\le\third+b(Y)-b(X)-t=b(Y)-\eps-t .
\]
So $d_i+d_j=\frac23+2\eps-t-d_k>\frac23+3\eps-b(Y)$, and this is $c+4\eps$, since $c=1-b(X)-b(Y)=\frac23-\eps-b(Y)$. Finally, every pair
inside $H$ contains $i$ or $j$, so $d_i+d_j\ge b(H)>\third$. Together with twice \eqref{eq:dd} this gives \eqref{eq:ddd}.

We call $w\in Y$ \emph{critical} for the pivot $v$ if $b\bigl((X-v)+w\bigr)>\third$.

\subsection{No critical good}
Suppose first that no $w\in Y$ is critical for any pivot. For $v\in H$ let $x_v=p_v+\rho-\third$. Then $x_v>0$ by \eqref{eq:p}. Moreover,
$p_v+\rho$ is at most $1$ minus the other two of the numbers $p_1,p_2,p_3$, so it is less than $\third+2\rho$, and by \eqref{eq:c} less than
$\frac23$. Hence $x_v<\third$. Let $N_v$ be the largest integer $N$ with $(N-1)x_v\le\third$. Then $N_v\ge2$.

We look at Proposition~\ref{prop:criterion} with $A=\{v\}$, $U=X-v$, $M=Y$ and $N=N_v$. Condition \cond p holds, since $v$ is a pivot and
no good is critical for $v$. Condition \cond b says that $(N_v-1)(\third+x_v)\le\frac{N_v}3$, and this is true. As there is no good division,
condition \cond a fails. With $q_v=1/(N_v+1)$ this means that
\[
  b(X-v)+q_v\bigl(2b(X-v,Y)+b(Y)\bigr)>\third .
\]
We add these inequalities for $v=1,2,3$. By \eqref{eq:d} the numbers $b(X-v)$ add up to $3b(X)-(d_1+d_2+d_3)=b(X)+t$, and
$b(X-v,Y)\le c$. With $\sigma=q_1+q_2+q_3$ we get $b(X)+t+\sigma\bigl(2c+b(Y)\bigr)>1=b(X)+b(Y)+c$, that is,
\begin{equation}\label{eq:sigma}
  t>(1-\sigma)\,b(Y)+(1-2\sigma)\,c .
\end{equation}

Let $x=x_1+x_2+x_3$. By \eqref{eq:p} we have $0<x\le(1-R-\rho-t)+3\rho-1=2\rho-R-t$, and the last part of \eqref{eq:c} gives
$2\rho-R\le\frac29-\frac43\eps$. Since $\eps>t/2$ by \eqref{eq:t},
\begin{equation}\label{eq:x}
  0<x<\tfrac29-\tfrac53t,\qquad\text{so}\qquad x<\tfrac29\quad\text{and}\quad t<\tfrac2{15} .
\end{equation}
By the choice of $N_v$ we have $N_vx_v>\third$. So $N_v+1>(1+3x_v)/(3x_v)$ and $q_v<3x_v/(1+3x_v)$. The function $s\mapsto3s/(1+3s)$ is concave
for $s\ge0$, so the sum of its values at $x_1,x_2,x_3$ is at most three times its value at $x/3$. Hence $\sigma<3x/(1+x)$, and $x<\frac29$ gives
$\sigma<\frac6{11}$.

If $\sigma\le\frac12$, then \eqref{eq:sigma} gives $t>\frac12b(Y)>\frac16$, against \eqref{eq:x}. If $\sigma>\frac12$, then $3x/(1+x)>\frac12$, so
$x>\frac15$, and \eqref{eq:x} gives $t<\frac35\bigl(\frac29-\frac15\bigr)=\frac1{75}$. But now $1-\sigma>0>1-2\sigma$, and since
$c<\third<b(Y)$, \eqref{eq:sigma} gives
\[
  t>\third(1-\sigma)+\third(1-2\sigma)=\tfrac23-\sigma>\tfrac23-\tfrac6{11}=\tfrac4{33}>\tfrac1{75} .
\]
Both cases are impossible. So some good is critical for some pivot.

\subsection{A critical good}
Let $w\in Y$ be critical for a pivot. We may assume that this is the pivot $1$; the good $w$ may be critical for $2$ or $3$, too. Since
$b\bigl((X-1)+w\bigr)=b(X-1)+b(w,X-1)$ and by \eqref{eq:d},
\begin{equation}\label{eq:w}
  b(w,X-1)>\third-b(X-1)=d_1-\eps .
\end{equation}
\emph{No other good $w'\in Y$ is critical for $2$ or $3$.} If $w'\ne w$ were critical for $i\in\{2,3\}$, then in the same way
$b(w',X-i)>d_i-\eps$, and \eqref{eq:dd} would give $c\ge b(w,X)+b(w',X)>d_1+d_i-2\eps>c+2\eps$. Contradiction.

Let $Z=Y-w$. This set may be empty. The sum of \eqref{eq:moveY} over all $z\in Z$ is $b(X,Z)\ge2r(Z)+r(w,Z)=\rho+r(Z)$. On the other hand,
$b(X,Z)=c-b(1w)-b(w,X-1)$. With \eqref{eq:w} we get
\begin{equation}\label{eq:Z}
  \rho+r(Z)\le b(X,Z)<c+\eps-d_1-b(1w).
\end{equation}
In particular $b(1w)<c+\eps-\rho$. By \eqref{eq:c} and \eqref{eq:t} we have $c-\rho\le\third-2\eps+R-2\rho<\third-2\eps$, so
\begin{equation}\label{eq:1w}
  b(1w)<\third .
\end{equation}

We look at Proposition~\ref{prop:criterion} with $N=2$ and $M=Z$ for the three choices of $U$ and $A$ in Table~\ref{tab:choices}. For $i=1,2,3$ let
$a_i$ and $b_i$ be the statements that condition \cond a or condition \cond b fails for the choice number $i$. In the table we have used
that $r(iw)+r(i,Z)=p_i$ for $i=2,3$ and $r(w,Z)+r(Z)=\rho$.

\begin{table}[ht]
\caption{Three choices for Proposition~\ref{prop:criterion}, with $N=2$ and $M=Z$}\label{tab:choices}
\begin{tabular}{@{}cccll@{}}
\toprule
$i$ & $U$ & $A$ & $a_i$: condition \cond a fails & $b_i$: condition \cond b fails\\
\midrule
$1$ & $\{1,w\}$ & $X-1$ & $3b(1w)+2b(\{1,w\},Z)+b(Z)>1$ & $2r(X-1)+r(X-1,Z)+r(Z)>\frac23$\\[2pt]
$2$ & $X-2$ & $\{2,w\}$ & $3b(X-2)+2b(X-2,Z)+b(Z)>1$ & $p_2+\rho+r(2w)>\frac23$\\[2pt]
$3$ & $X-3$ & $\{3,w\}$ & $3b(X-3)+2b(X-3,Z)+b(Z)>1$ & $p_3+\rho+r(3w)>\frac23$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:pairs}
At most one of the statements $a_1,a_2,a_3$ is true, and at most one of $b_1,b_2,b_3$. If $b(\{1,w,y\})>\third$ for some $y\in Z$, then neither
$a_2$ nor $a_3$ is true.
\end{lemma}

\begin{table}[ht]
\caption{Why two statements with the same letter are not both true. Here $\{i,j\}=\{2,3\}$}\label{tab:pairs}
\begin{tabular}{@{}lll@{}}
\toprule
pair & would imply & but\\
\midrule
$b_2$ and $b_3$ & $(\{1,w\},V\setminus\{1,w\})$ is good & there is no good division\\
$a_2$ and $a_3$ & $4\eps<2t$ & $t<2\eps$ by \eqref{eq:t}\\
$a_1$ and $a_i$ & $3(d_1+d_i)<\third+2c+5\eps$ & $3(d_1+d_i)>\third+2c+8\eps$ by \eqref{eq:ddd}\\
$b_1$ and $b_i$ & $d_1+d_j<c+\eps$ & $d_1+d_j>c+4\eps$ by \eqref{eq:dd}\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Let $\{i,j\}=\{2,3\}$. We derive the middle column of Table~\ref{tab:pairs}. From \eqref{eq:p} we get
$p_2+p_3\le1-R-\rho-t-p_1<\frac23-R-t$.

\emph{$b_2$ and $b_3$.} These statements give $r(2w)+r(3w)>\frac43-2\rho-p_2-p_3$. Let $Q=V\setminus\{1,w\}$. The pairs $1y$ with $y\in Y$ and
the pairs $2w$ and $3w$ do not lie inside $Q$. Hence $r(Q)$ is at most
\[
  1-p_1-r(2w)-r(3w)<2\rho-\third+(p_2+p_3)-p_1<2\rho-\third+\bigl(\tfrac23-R-t\bigr)-\bigl(\third-\rho\bigr)\le3\rho-R<\third
\]
by \eqref{eq:c}. With \eqref{eq:1w} we see that $(\{1,w\},Q)$ is good.

\emph{$a_2$ and $a_3$.} We add the two inequalities. By \eqref{eq:d} we have $b(X-2)+b(X-3)=2b(X)-d_2-d_3=d_1+t$. By \eqref{eq:Z} each of
$b(X-2,Z)$ and $b(X-3,Z)$ is less than $c+\eps-d_1$, and $b(Z)\le b(Y)=\frac23-\eps-c$. So
\[
  2<3(d_1+t)+4(c+\eps-d_1)+2\bigl(\tfrac23-\eps-c\bigr)=\tfrac43-d_1+3t+2c+2\eps .
\]
On the other hand, \eqref{eq:d} and $d_2+d_3\le p_2+p_3<\frac23-R-t$ give $d_1>2\eps+R$. Hence $\frac23+R<3t+2c$. Since
$2c\le\frac23-4\eps+2R-2\rho$ by \eqref{eq:c}, we get $4\eps<3t+R-2\rho$, and by \eqref{eq:t} the right side is less than $2t$.

\emph{$a_1$ and $a_i$.} We add the two inequalities. The sum of $2b(1,Z)$ and $2b(X-i,Z)$ is at most $4b(X,Z)$, and
$2b(w,Z)+2b(Z)=2b(Y)$. By \eqref{eq:Z}, $3b(1w)+4b(X,Z)<4(c+\eps-d_1)$. So
\[
  2<4(c+\eps-d_1)+2\bigl(\tfrac23-\eps-c\bigr)+3\bigl(\third+\eps-d_i\bigr)=\tfrac73+2c+5\eps-4d_1-3d_i .
\]
Since $d_1\ge0$, this gives the third line of the table.

\emph{$b_1$ and $b_i$.} We add the two inequalities. We have $r(X-1)\le R$ and $r(X-1,Z)+r(iw)\le r(X-1,Y)=C-p_1$, and
$p_i\le C-p_1-p_j$ by \eqref{eq:p}. So
\[
  \tfrac43<2R+(C-p_1)+r(Z)+(C-p_1-p_j)+\rho=2-\rho+r(Z)-2p_1-p_j ,
\]
because $R+C=1-\rho$. With $p_1>\third-\rho$ we get $p_j<\rho+r(Z)$. Now $d_j\le p_j$ and \eqref{eq:Z} give $d_1+d_j<c+\eps$.

\emph{The last statement.} Suppose that $b(1w)+b(1y)+b(wy)>\third$ with $y\in Z$ and that $a_i$ is true. We add the two inequalities. We have
$b(1y)+2b(X-i,Z)\le3b(X,Z)$ and $b(wy)+b(Z)\le b(Y)$, and by \eqref{eq:Z}, $b(1w)+3b(X,Z)<3(c+\eps-d_1)$. So
\[
  \tfrac43<3(c+\eps-d_1)+\bigl(\tfrac23-\eps-c\bigr)+3\bigl(\third+\eps-d_i\bigr)=\tfrac53+2c+5\eps-3(d_1+d_i),
\]
and this contradicts \eqref{eq:ddd}, too.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
For the choices $2$ and $3$ condition \cond p holds, because $2$ and $3$ are pivots and no good in $Z$ is critical for them. As there is no good
division, $a_2$ or $b_2$ is true, and $a_3$ or $b_3$ is true. By Lemma~\ref{lem:pairs} it is impossible that $a_2$ and $a_3$ are both false, because then
$b_2$ and $b_3$ would both be true. Hence the last part of the lemma shows that $b(\{1,w,y\})\le\third$ for all $y\in Z$. Together with \eqref{eq:1w} this
is condition \cond p for the first choice. So $a_1$ or $b_1$ is true as well. Now three of the six statements are true, one for each index, and two of them
have the same letter. This contradicts Lemma~\ref{lem:pairs}. So there is a good division.
\end{proof}

\section{An algorithm}\label{sec:algorithm}

The proof tells how to find a good division for $n_1\ge1$ and $n_2\ge1$ agents. The values of $r$ are now multiples of $1/n_1$, and those of
$b$ are multiples of $1/n_2$.

We begin with $X=V$ and $Y=\emptyset$, where $b(X)+r(Y)=1$. As long as it makes $b(X)+r(Y)$ smaller, we move a single good or
exchange $X$ and $Y$. The sum is a multiple of $1/(n_1n_2)$, so this ends after at most $n_1n_2$ steps. If neither $(X,Y)$ nor $(Y,X)$
is good, we may assume that $b(X)>\third$. Then \eqref{eq:moveX}, \eqref{eq:moveY} and \eqref{eq:swap} hold, and the proof uses nothing
else about the choice of $(X,Y)$.

If $b(H)\le\third$, we begin with $T=X\setminus H$ and remove goods from $T$, one at a time, as long as $b(X\setminus T)\le\third$ remains true.
In the end $T$ is minimal with this property. It has at least two elements, because it contains no pivot, and the proof of
Lemma~\ref{lem:single} shows that $(X\setminus T,Y\cup T)$ is good. If $b(H)>\third$ and none of the divisions $(X-v,Y+v)$ with a pivot $v$ is
good, then there are two or three pivots, and Proposition~\ref{prop:criterion} gives a good division for one of at most three choices: for the choice in
Section~\ref{sec:two}, or for $A=\{v\}$, $U=X-v$, $M=Y$, $N=N_v$ with a pivot $v$, or for a choice in Table~\ref{tab:choices}. In the last case we
first test the division $(\{1,w\},V\setminus\{1,w\})$. Since $x_v$ is a positive multiple of $1/(3n_1)$, we have $N_v\le n_1+1$.

It remains to find the parts $M_i$ in Proposition~\ref{prop:criterion}. In the proof of Lemma~\ref{lem:two} we need of the partition
$M=A\cup D$ only that $b(A,D)$ does not grow if a single element other than $u_1$ and $u_2$ is moved. Since $b(A,D)$ is a multiple of
$1/n_2$ and at most $1$, such a partition is found after at most $n_2$ moves. The minimal sets $T$ are found by removing elements one at a
time, because $F(T)$ does not grow if $T$ gets smaller, and Lemma~\ref{lem:parts} needs at most $N-2$ of them. So the number of steps is
bounded by a polynomial in $n_1$, $n_2$ and the number of goods, and Corollary~\ref{cor:agents} is proved. For arbitrary real weights we claim only
that a good division exists.

\section{Checks by computer}\label{sec:programs}

The proof does not depend on a computer. Two Python programs without common code and a data file accompany this paper as ancillary files.
The program \file{verify.py} tests the examples of the introduction and all pairs of groups with up to $6$ agents for $4$ goods and with up to
$5$ agents for $5$ goods. It runs the algorithm of Section~\ref{sec:algorithm} on $40\,000$ instances. In about $6\,000$ of them neither $(X,Y)$ nor
$(Y,X)$ is good. There all parts of the proof occur, and the program tests the inequalities on the way. The program \file{second\_check.py} verifies the linear statements of
Sections~\ref{sec:xy} and~\ref{sec:three} for sets $S$ and $Z$ of any size: the file \file{certificates.json} contains multipliers which show that the
opposite of each statement contradicts the conditions from which we derived it. It also tries all divisions for many instances with $3$
to $8$ goods.

The data file contains, in addition, a second proof of the part after Lemma~\ref{lem:H}, which was found first. It divides $V\setminus H$ into
three classes with as much blue weight between the classes as possible. Case trees with $12$, $122$ and $462$ leaves for $2$, $3$ and $4$ pivots show
that one of the $2^{|H|+3}$ divisions that do not cut a class is good. Each leaf lists linear conditions with multipliers that contradict each other.
A single leaf can be checked by hand. The simplest ones name three red sets of which no two have a pair in common, and each of them would have weight
more than~$\third$.

\section{Open questions}\label{sec:open}

\emph{More wanted goods.} Suppose that every agent wants $c\ge3$ goods and is satisfied with one of them. The largest fraction that can be
guaranteed in both groups is at least $1-2/(2^c+1)$ and at most $1-1/2^c$ \cite[Theorem 3.17 and Proposition 3.3]{SHS}. For $c=3$ this means between
$7/9$ and $7/8$. The Fano plane gives the better upper bound $6/7$: let the goods be its seven points, and let each group have seven agents, one for
each line, who want the three points of this line. One of the groups gets at most three points. If these are the points of a line, then an agent of the
other group gets nothing. If not, they meet at most six of the seven lines, and an agent of the group itself gets nothing. Is $6/7$ the right number
for $c=3$? A companion paper \cite{Five} shows that $5/6$ is always possible. For $c=2$ the triangle plays the role of the Fano plane, and by Theorem~\ref{thm:main} nothing is worse.

\emph{More groups.} For $k$ groups in which every agent wants $k$ goods and is satisfied with one of them, the fraction is at least $1/3$
and at most $k/(2k-1)$ \cite[Theorem 5.14 and Proposition 5.1]{SHS}. By Corollary~\ref{cor:agents} the upper bound is the exact value for
$k=2$. For three groups the fraction lies between $1/3$ and $3/5$. Is it $3/5$?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}